\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Axioms for the category of von Neumann algebras},
  pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\CC}{\mathcal C}
\newcommand{\W}{\mathbf W^*}
\newcommand{\segm}{\mathscr D}
\newcommand{\cpx}{\mathbb C}
\newcommand{\real}{\mathbb R}
\newcommand{\quat}{\mathbb H}
\newcommand{\BH}{\mathcal B}
\newcommand{\Prj}{\operatorname{Proj}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\smon}{\hookrightarrow}
\newcommand{\iso}{\cong}
\newcommand{\Mat}{M_2(\cpx)}
\newcommand{\Op}{\mathrm{Op}}
\newcommand{\Id}{\mathrm{Id}}

\title{Axioms for the category of von Neumann algebras}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We characterize the ordinary category of complex von Neumann algebras and normal unital $*$-homomorphisms. The square and cube of the initial object recover projections and their order. A lattice condition identifies the infinite type~I factors. Joint fixed objects of reflections recover their unital von Neumann subalgebras, and graphs in products recover the arrows. A common copy of~$\Mat$ fixes the relative order of multiplication among these factors. The proof allows arbitrary Hilbert dimension and type~$\mathrm{I}_2$ summands.

Dropping the requirement that the initial object have all small powers yields precisely the full subcategories defined by bounds on representation dimension. In each case the autoequivalences are, up to natural isomorphism, the identity and passage to the opposite algebra. Every natural transformation between autoequivalences is invertible.
\end{abstract}

\tableofcontents

\section{Introduction}

A von Neumann algebra~$M$ and its opposite have exactly the same projections, with the same order and orthocomplementation. What extra information do we gain by considering two algebras at a time? Take the transpose~$T$ on~$\Mat$. It acts on projections by an ortholattice automorphism. Yet the pairs~$(p,Tp)$, with~$p$ a projection, cannot be exactly the projections of a unital $*$-subalgebra of~$\Mat\oplus\Mat$. Such an algebra would be spanned by its projections and would therefore equal the graph of~$T$. But the matrix units give
\begin{equation*}
 (e_{12},e_{21})(e_{21},e_{12})=(e_{11},e_{22})\notin\operatorname{graph}(T)\,.
\end{equation*}
Reversing multiplication in just the second summand makes this graph a subalgebra. Thus subobjects of a product can distinguish the two \emph{relative} orders of multiplication.

We ask which properties of an ordinary category recover the complex von Neumann algebras together with their normal unital $*$-homomorphisms. Theorem~\ref{main} gives a criterion using an initial object and its powers, certain binary products, and fixed objects of automorphisms. The criterion uses no chosen tensor product, dagger or linear structure on morphism sets. Its geometric content lies in a condition on sets of arrows, and its analytic content in a categorical form of the bicommutant property.

The question is related to the characterization of Hilbert spaces and bounded operators by Heunen and Kornell~\cite{HK}. For operator algebras, Alfsen and Shultz~\cite{AS} study how an orientation selects an associative product compatible with a Jordan structure. Heunen and Reyes~\cite[Proposition 4.10 and Corollary 4.12]{HR} give a fully faithful functor from~$AW^*$-algebras to active lattices. Their invariant includes a group generated by symmetries and its action on projections. Their theorem covers type~$\mathrm{I}_2$. Our starting data are the objects and arrows of an arbitrary category. We must recognize both the algebras that occur and the functions on their projections that come from arrows.

We use graphs twice. The cube of the initial object has eight points. Counting them in a graph proves uniqueness of the witness for an order relation (Lemma~\ref{epic}). This lets us identify the order on a subobject with the order inherited from its ambient factor. For a general graph, bijectivity on projections makes its first coordinate an isomorphism. Inverting it recovers a normal homomorphism up to the relative choice of multiplication (Proposition~\ref{graph}).

The example of~$\Mat$ now plays a second role. Every infinite type~I factor contains a unital copy of this algebra. Comparing two representations of its identity arrow forces a consistent choice of multiplication throughout the category (Lemma~\ref{orient}). The powers of the initial object determine the range of representation dimensions (Theorem~\ref{classification}). Simultaneous reversal of multiplication accounts for the only nontrivial autoequivalence up to natural isomorphism (Theorem~\ref{rigid}).

\section{The recognition theorem}\label{criterion}

We denote the category of complex von Neumann algebras by~$\W$. Its arrows are normal unital $*$-homomorphisms. We include the zero algebra with~$0=1$. All homomorphisms and antihomomorphisms are complex-linear. Fix Grothendieck universes~$\mathcal U\in\mathcal V$. Small sets, Hilbert spaces and algebras belong to~$\mathcal U$. Categories to which we apply the recognition axioms are small in~$\mathcal V$ with small hom-sets. We make simultaneous choices in~$\mathcal V$.

\subsection{Projections as points}

In~$\W$ the scalar algebra~$\cpx$ is initial. An arrow~$\cpx^2\to M$ is determined by the projection~$p$ to which it sends~$(1,0)$, since it has the form
\begin{equation*}
  (\lambda,\mu)\longmapsto \lambda p+\mu(1-p)\,.
\end{equation*}
An arrow~$\cpx^3\to M$ specifies three orthogonal projections with sum~$1$. Reading the first projection and the sum of the first two gives a pair~$p\le q$. Conversely, such a pair specifies the triple~$(p,q-p,1-q)$. This description of order makes sense before we have any way to subtract projections.

Let~$\CC$ have an initial object~$I$ with powers~$P=I^2$ and~$Q=I^3$. Write~$\pi_1,\pi_2:P\to I$ for the projections, $\tau$ for the transposition of~$P$ and~$!_X:I\to X$ for the unique arrow. Put
\begin{equation*}
 UX=\CC(P,X),\qquad 1_X={!_X}\pi_1,\qquad 0_X={!_X}\pi_2,\qquad x^\perp=x\tau\,.
\end{equation*}
We call elements of~$UX$ \emph{points} and write~$\id_X$ for the identity arrow. The two points of~$Q$ used to test order are
\begin{equation*}
 a=\langle\pi_1,\pi_2,\pi_2\rangle,\qquad b=\langle\pi_1,\pi_1,\pi_2\rangle\,.
\end{equation*}
For~$x,y\in UX$ define
\begin{equation}\label{order}
 x\le y\quad\Longleftrightarrow\quad
 \text{there is a map }t:Q\to X\text{ with }ta=x\text{ and }tb=y\,.
\end{equation}
The functor~$U$ acts by postcomposition. It sends each arrow to a function preserving the relation, the distinguished points and the involution. On products these data are coordinatewise, since witnesses in~\eqref{order} can be paired. We do not yet assume that~\eqref{order} is a partial order.

\subsection{Ambient objects and reflections}

We first single out the objects whose points have the geometry of a complex Hilbert space. In a lattice with least element~$0$, an atom covers~$0$ and the height of~$r$ is at least~$n$ if a chain from~$0$ to~$r$ has~$n$ strict steps. Write~$x\perp y$ if~$x\le y^\perp$.

\begin{definition}\label{ambient}
An object~$B$ is \emph{ambient} if the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item With the distinguished bounds, relation and involution above, $UB$ is a complete irreducible atomistic orthomodular lattice satisfying the covering law.
\item There are pairwise orthogonal elements~$r,s,t$ of height at least four and an automorphism~$w$ of~$B$ such that~$v=Uw$ satisfies
\begin{equation}\label{shift}
 v(t)<t,\qquad v|_{[0,r]}=\id,\qquad v|_{[0,s]}=\id,\qquad
 v^2|_{[0,r\vee s]}\ne\id\,.
\end{equation}
\end{enumerate}
\end{definition}

Here orthomodularity means that~$y=x\vee(y\wedge x^\perp)$ whenever~$x\le y$ in the orthocomplemented lattice. Every element is a join of atoms, and the covering law requires~$x\vee p$ to cover~$x$ whenever~$p$ is an atom with~$p\nleq x$. Irreducibility means that the only~$z$ satisfying~$y=(y\wedge z)\vee(y\wedge z^\perp)$ for every~$y$ are~$0$ and~$1$.

\begin{definition}\label{reflection}
Let~$B$ be ambient. For~$0<p<1$ in~$UB$, a \emph{reflection at~$p$} is an automorphism~$u$ of~$B$ with~$u^2=\id_B$ and~$Uu\ne\id$ such that~$Uu$ fixes both~$[0,p]$ and~$[0,p^\perp]$ pointwise. A \emph{joint fixed object} of a family~$(u_i)_{i\in J}$ is an arrow~$m:X\to B$ universal among arrows~$f$ into~$B$ satisfying~$u_i f=f$ for all~$i$.
\end{definition}

In particular, $m$ is monic. For the empty family we can take~$\id_B$. In a full operator algebra a reflection acts by conjugation with~$1-2p$. Its fixed algebra is the commutant of~$p$. This is the link between the geometry of~$UB$ and the subobjects of~$B$.

\subsection{The axioms}

Consider the following conditions on~$\CC$.
\begin{enumerate}[label=\textup{\textbf{(A\arabic*)}},leftmargin=3.6em]
\item\label{ax1} There are an initial object~$I$, a terminal object and powers~$P=I^2$, $Q=I^3$. The projections~$\pi_1,\pi_2$ are distinct and~$P$ is a generator.
\item\label{ax2} Every nonterminal object admits a monomorphism into an ambient object. Any two ambient objects have a product in~$\CC$.
\item\label{ax3} For every ambient~$B$ and every~$0<p<1$ in~$UB$, a reflection at~$p$ exists.
\item\label{ax4} In every ambient~$B$, each small family of reflections has a joint fixed object. Every monomorphism into~$B$ is a joint fixed object of such a family.
\end{enumerate}
The generator condition says that~$U$ is faithful. The axioms quantify over sets of arrows, including arbitrary subsets in the completeness requirement and small families in~\ref{ax4}. They are invariant under equivalence, since the initial object and its powers are specified by universal properties and the tests on points are transported by the induced bijections on morphism sets.

\begin{theorem}[Recognition]\label{main}
A locally small category~$\CC$ is equivalent to~$\W$ if and only if it satisfies \ref{ax1}--\ref{ax4} and the power~$I^S$ exists for every small set~$S$.
\end{theorem}

To describe the role of the last requirement, let~$\segm$ be a nonempty initial segment of the infinite small cardinals, possibly the whole class. Thus~$\aleph_0\le\lambda\le\kappa\in\segm$ implies~$\lambda\in\segm$. Write~$\W_{\segm}$ for the full subcategory consisting of zero and the algebras admitting a faithful normal unital representation on a Hilbert space of dimension at most some~$\kappa\in\segm$.

\begin{theorem}[Representation dimensions]\label{classification}
The categories satisfying \ref{ax1}--\ref{ax4} are, up to equivalence, precisely the categories~$\W_{\segm}$. The initial segment is uniquely determined by
\begin{equation}\label{sizes}
 \segm=\{\,|S|: S\text{ is infinite and small, and }I^S\text{ exists in }\CC\,\}\,.
\end{equation}
\end{theorem}

For instance, $\segm=\{\aleph_0\}$ gives the category of algebras with a faithful normal representation on a separable Hilbert space. It has countable powers of the initial object and no uncountable ones. Theorem~\ref{main} is the case of Theorem~\ref{classification} in which all infinite small cardinals occur.

\section{Hilbert space geometry}\label{geometry}

Condition~\eqref{shift} uses one automorphism for two purposes. Its action on~$t$ produces an infinite orthogonal sequence of equal length. Its action on~$r\vee s$ distinguishes complex scalars from real and quaternionic scalars. We give the argument, following the use of automorphisms in Mayet's work~\cite{Mayet}, to make the dimension assumptions explicit.

\subsection{The field and the reflections}

For a von Neumann algebra~$M$ let~$\Prj(M)$ denote its ortholattice of projections. We identify closed subspaces of a Hilbert space~$H$ with their orthogonal projections in~$\BH(H)$.

\begin{lemma}\label{geo}
For each ambient~$B$ there are an infinite-dimensional complex Hilbert space~$H_B$ and an ortholattice isomorphism
\begin{equation*}
 \theta_B:UB\longrightarrow\Prj(F_B),\qquad F_B=\BH(H_B)\,.
\end{equation*}
In any such coordinates a reflection at~$p$ acts by conjugation with~$1-2\theta_B(p)$. It fixes exactly the projections commuting with~$\theta_B(p)$.
\end{lemma}

\begin{proof}
By Piron's representation theorem for complete irreducible atomistic ortholattices with the covering law and height at least four, $UB$ is the lattice of orthoclosed subspaces of an anisotropic Hermitian space~$E$ over a division ring with involution. Orthomodularity of the lattice makes~$E$ an orthomodular space~\cite[Theorem 3.2 and Lemma 3.4]{V}. Let~$R,S,T$ correspond to~$r,s,t$. The automorphism~$v$ fixes every subspace in~$[0,R]$. Since~$\dim R\ge 2$ and~$\dim E\ge 3$, the lifting theorem~\cite[Theorem 3.6]{V} gives a unitary~$V$ inducing~$v$ and equal to the identity on~$R$.

The strict inclusion~$VT\subsetneq T$ and orthomodularity give a nonzero vector~$\xi\in T\cap(VT)^\perp$. For~$n>m\ge 0$, the vector~$V^{n-m}\xi$ belongs to~$VT$, whence
\begin{equation*}
 V^n\xi\perp V^m\xi,\qquad
 \langle V^n\xi,V^n\xi\rangle=\langle\xi,\xi\rangle\,.
\end{equation*}
Use left vector space notation, with the form linear in its first variable. For~$d=\langle\xi,\xi\rangle=d^*\ne0$, replacing the form by~$\langle x,y\rangle d^{-1}$ and the involution by~$q\mapsto d q^* d^{-1}$ makes the sequence orthonormal while preserving orthogonality and the unitarity of~$V$~\cite[\S 1]{Hol}. Sol\`er's theorem~\cite[Theorem 3.5]{V} now gives a classical Hilbert space over~$\real$, $\cpx$ or~$\quat$. Only the sequence needs to be countable.

Each ray of~$S$ is invariant under~$V$. Write~$Vx=\lambda_x x$ for nonzero~$x\in S$. Comparing~$x,y,x+y$ for independent vectors gives a common coefficient~$\lambda$, since dependent vectors can be compared through a third vector. Comparing~$V(qx)$ with~$qVx$ shows that~$\lambda$ is central. It has modulus one. Over~$\real$ or~$\quat$ this forces~$\lambda=\pm1$, so~$V^2$ would fix~$R\oplus S$ pointwise, contrary to~\eqref{shift}. This leaves~$\cpx$ with its usual conjugation. The basis rays inject into~$UB$, so we may take~$H_B$ small.

For a reflection, at least one of the ranges of~$\theta_B(p)$ and~$1-\theta_B(p)$ has dimension at least two. Apply the lifting theorem with the implementing unitary equal to the identity on that summand. On the other summand it is scalar, by invariance of every ray, also in dimension one. The square of the unitary induces the identity and fixes the first summand pointwise, so uniqueness in the lifting theorem makes its square the identity. The scalar must be~$-1$ by nontriviality. Changing the overall sign leaves conjugation unchanged, and a projection commutes with~$1-2\theta_B(p)$ exactly when it commutes with~$\theta_B(p)$.
\end{proof}

\subsection{The concrete categories}

We use the following facts about von Neumann algebras~\cite[Chapters II and III]{Tak}. The linear span of the projections is norm dense by spectral approximation. The kernel of a normal $*$-homomorphism is generated by a central projection. Its range is a von Neumann algebra. Indeed, on the complementary central summand the map is isometric. The unit ball of the range is therefore ultraweakly compact, so the range is ultraweakly closed by the Krein--{\v S}mulian theorem. Corestricting a normal map to a von Neumann subalgebra containing its image preserves normality, since bounded increasing nets of self-adjoint elements have the same suprema there. A $*$-isomorphism is normal in both directions by order preservation. Passing to the opposite algebra gives the corresponding facts for $*$-antihomomorphisms.

\begin{lemma}\label{typeI}
If~$\Prj(M)$ is irreducible and has an atom, then~$M$ is isomorphic to~$\BH(K)$ for some Hilbert space~$K$.
\end{lemma}

\begin{proof}
For projections~$p,z$, the equality~$p=(p\wedge z)\vee(p\wedge z^\perp)$ says that the range of~$p$ reduces~$z$, or equivalently that~$p$ commutes with~$z$. Spectral approximation thus identifies the lattice centre with the central projections and shows that~$M$ is a factor. We recall the type~I argument (cf.~\cite[Theorem 4.2.1]{Jones}) in arbitrary dimension.

Let~$e$ be an atom. Since~$0,e$ are the only projections of~$eMe$, spectral approximation gives~$eMe=\cpx e$. On~$K=Me$ define an inner product by
\begin{equation*}
 y^*x=\langle x,y\rangle e\qquad (x,y\in K)\,.
\end{equation*}
Its norm is the operator norm. Thus~$K$ is complete as the range of the bounded idempotent~$x\mapsto xe$ on~$M$. Left multiplication gives a unital $*$-representation~$L:M\to\BH(K)$. It is normal since all its matrix coefficients are normal by~$\langle L(a)x,y\rangle e=y^*ax$. Its kernel is zero because~$M$ is a factor and~$K\ne0$.

The range contains every rank-one operator, since~$L(xy^*)z=\langle z,y\rangle x$. Let~$P_F$ project onto~$F$ as~$F$ runs through the finite-dimensional subspaces of~$K$ ordered by inclusion. For each~$A\in\BH(K)$ the net~$P_F A P_F$ converges strongly to~$A$. The range is a von Neumann algebra, so it equals~$\BH(K)$.
\end{proof}

\begin{proposition}\label{concrete}
Every~$\W_{\segm}$ satisfies \ref{ax1}--\ref{ax4}. Its ambient objects are precisely the algebras isomorphic to~$\BH(H)$ with~$\dim H\in\segm$.
\end{proposition}

\begin{proof}
The initial and terminal objects are~$\cpx$ and zero. Finite products are direct sums, represented on finite Hilbert direct sums. They remain in~$\W_{\segm}$ since the maximum of finitely many cardinals in~$\segm$ belongs to~$\segm$. The description in Section~\ref{criterion} identifies~$UM$ with~$\Prj(M)$, including order and complementation. Projections determine homomorphisms, so~$P$ is a generator. Monomorphisms are precisely injections, since a nonzero kernel contains a nonzero projection, giving two distinct points with the same image.

For ambient~$B$, Lemmas~\ref{geo} and~\ref{typeI} give~$B\iso\BH(H)$ with~$H$ infinite-dimensional. The rank-one projections associated to an orthonormal basis remain nonzero and orthogonal in any faithful representation. Thus~$\dim H\in\segm$.

Conversely, the lattice of closed subspaces of an infinite-dimensional complex Hilbert space has the properties in Definition~\ref{ambient}(i). In particular, adjoining a ray outside a closed subspace gives a closed extension of codimension one over that subspace. Choose mutually orthogonal subspaces~$R,S,L$ with~$\dim R=\dim S=4$ and~$L\iso\ell^2(\mathbb Z)$. Take a unitary acting by~$1$ on~$R$, by~$i$ on~$S$, by the bilateral shift~$e_n\mapsto e_{n+1}$ on~$L$, and by~$1$ elsewhere. Conjugation satisfies~\eqref{shift} with~$T$ the closed span of the~$e_n$ for~$n\ge0$. The square moves the ray of~$x+y$ for nonzero~$x\in R$ and~$y\in S$.

Every nonzero object has a faithful normal unital representation on an allowed space, which can be amplified to infinite dimension by tensoring with~$\ell^2(\mathbb N)$. This gives~\ref{ax2}. Conjugation by~$1-2p$ gives~\ref{ax3}. By Lemma~\ref{geo} and spectral approximation, every reflection at~$p$ acts this way on the whole algebra. The fixed algebra of a family is therefore the commutant of the corresponding projections. It acts on the same Hilbert space, and its inclusion has the required universal property by normality of corestriction.

Finally, a monomorphism into~$\BH(H)$ identifies its domain normally with a unital von Neumann subalgebra~$M$. The bicommutant theorem and spectral approximation give
\begin{equation}\label{bicomm}
 M=(M')'=\Prj(M')'\,,
\end{equation}
where primes denote commutants in~$\BH(H)$. Discarding~$0,1$ from the last set of generators yields the family of reflections required in~\ref{ax4}.
\end{proof}

\section{Subobjects and the projection order}\label{subobjects}

Assume \ref{ax1}--\ref{ax4}. We first recover subalgebras from sets of points. Recovering the order on those sets requires an additional argument, since the witnesses in~\eqref{order} take values in the ambient object and must be shown to factor through the subobject.

A terminal object has just one point. It admits no arrow to an ambient object, since such an arrow would identify the two bounds there. By~\ref{ax2} it has no arrow to any nonterminal object. In particular, a product of two ambient objects is nonterminal. Also~$I$ is nonterminal since~$\pi_1\ne\pi_2$, so at least one ambient object exists.

Fix coordinates~$\theta_B$ from Lemma~\ref{geo} on each ambient~$B$. For a mono~$m:X\smon B$ write~$\theta_m=\theta_B\circ Um$ and~$S_m=\im\theta_m$.

\begin{lemma}\label{sub}
The assignment~$m\mapsto S_m$ identifies the subobjects~$\Sub(B)$, ordered by factorization, with the sets~$\Prj(M)$ for unital von Neumann subalgebras~$M\subseteq F_B$, ordered by inclusion. Write~$S_m=\Prj(M_m)$. An arrow~$h:Y\to B$ factors through~$m$ if and only if~$\im(\theta_B\circ Uh)\subseteq S_m$.
\end{lemma}

\begin{proof}
By~\ref{ax4} the arrow~$m$ is the joint fixed object of reflections~$u_i$ at points~$p_i$. Its universal property applied to arrows from~$P$, together with Lemma~\ref{geo}, gives
\begin{equation*}
 S_m=\Prj\big(\{\theta_B(p_i):i\in J\}'\big)\,.
\end{equation*}
Conversely, for a given~$M$ take the nontrivial projections in~$M'$ and use~\ref{ax3} and~\ref{ax4} to form the joint fixed object of the corresponding reflections. Equation~\eqref{bicomm} gives precisely~$\Prj(M)$. Spectral approximation determines the algebra from that set.

If the points of~$h$ lie in~$S_m$ in these coordinates, then~$U(u_i h)=Uh$ for every~$i$. Faithfulness of~$U$ gives~$u_i h=h$, so~$h$ factors through~$m$. The converse follows by composition. Taking~$h$ monic proves the assertion about subobjects.
\end{proof}

The next step explains why the two points~$a,b$ suffice to test an entire arrow out of~$Q$. The key is to count the projections of a subalgebra representing a graph with domain~$Q$.

\begin{lemma}\label{epic}
The set~$UI$ consists of~$\pi_1,\pi_2$, and the arrows~$a,b:P\to Q$ are jointly epic.
\end{lemma}

\begin{proof}
Choose a monomorphism~$i:I\smon B$. By Lemma~\ref{sub}, the scalar subalgebra~$\cpx 1\subseteq F_B$ is represented by some~$k:K\smon B$. Initiality gives~$i=k\,!_K$. Hence~$Ui$ is injective with at most two values. The distinct points~$\pi_1,\pi_2$ exhaust~$UI$.

The three projections~$Q\to I$ witness~$1_I\le1_I$, $0_I\le1_I$ and~$0_I\le0_I$, respectively. The reverse inequality~$1_I\le0_I$ is impossible after applying~$Ui$. Thus~$UQ$ is the eight-element Boolean lattice. Its atoms are~$a$, $c=\langle\pi_2,\pi_1,\pi_2\rangle$ and~$b^\perp$.

For any monomorphism~$l:Q\smon E$ into an ambient object, the three atoms map under~$\theta_l$ to nonzero pairwise orthogonal projections in~$M_l$. This uses only injectivity and preservation of the bounds, order and orthocomplements. If their sum were smaller than~$1$, the remaining projection and the three images would give sixteen distinct partial sums in~$\Prj(M_l)$. Yet~$\theta_l$ is a bijection from~$UQ$ onto~$\Prj(M_l)$. Hence
\begin{equation*}
 \theta_l(c)=\theta_l(b)-\theta_l(a)\,.
\end{equation*}
The two bounds, the atoms and their complements exhaust~$UQ$, so~$\theta_l$ is determined by its values on~$a,b$.

Suppose~$f,g:Q\to X$ agree on~$a,b$. For terminal~$X$ there is nothing to prove. Otherwise choose monomorphisms~$m:Q\smon B$ and~$n:X\smon D$ into ambient objects. By~\ref{ax2} we can also choose~$j:B\times D\smon E$ with~$E$ ambient. The two graph maps
\begin{equation*}
 j\langle m,nf\rangle,\qquad j\langle m,ng\rangle:Q\longrightarrow E
\end{equation*}
are monic because their first coordinate before applying~$j$ is monic. They agree on~$a,b$, hence on every point by the preceding count. Faithfulness gives equality of the graph maps. Cancelling~$j$ and then~$n$ gives~$f=g$.
\end{proof}

\begin{corollary}\label{iso}
For every~$m:X\smon B$ with~$B$ ambient, $\theta_m:UX\to\Prj(M_m)$ is an ortholattice isomorphism. An arrow between nonterminal objects that is bijective on points is invertible.
\end{corollary}

\begin{proof}
Suppose~$mx\le my$ and choose a witness~$t:Q\to B$. For each reflection~$u_i$ defining~$m$, the maps~$u_i t$ and~$t$ agree on~$a,b$. Lemma~\ref{epic} gives~$u_i t=t$. Thus~$t$ factors through~$m$, and monicity makes the factor a witness to~$x\le y$. This proves order reflection. The bijection~$\theta_m$ already preserves the bounds and complementation.

If~$Uf$ is bijective for~$f:X\to Y$, then faithfulness makes~$f$ monic. Embed~$Y$ by~$n:Y\smon B$. The subobjects~$nf$ and~$n$ have the same set of points. By Lemma~\ref{sub} they represent the same subobject, so cancelling~$n$ shows that~$f$ is an isomorphism.
\end{proof}

\section{Graphs in products}\label{graphs}

The order on points recovers the two central summands of a product of ambient objects. To compare their multiplications we use the subalgebras whose first coordinate is an isomorphism. We begin with the operator-algebraic part of this argument.

\subsection{Graphs of projection maps}

\begin{lemma}\label{algraph}
Let~$M,N$ be von Neumann algebras and~$u:\Prj(M)\to\Prj(N)$ a function. It extends to a normal unital $*$-homomorphism~$M\to N$ if and only if
\begin{equation}\label{eqgraph}
 \{(p,u(p)):p\in\Prj(M)\}=\Prj(R)
\end{equation}
for a unital von Neumann subalgebra~$R\subseteq M\oplus N$. The extension is unique, and~$R$ is its graph.
\end{lemma}

\begin{proof}
The graph of a normal unital $*$-homomorphism~$\Phi$ is the range of the normal unital embedding~$x\mapsto(x,\Phi(x))$. Its projections give~\eqref{eqgraph}.

Conversely, let~$r_1,r_2$ be the coordinate homomorphisms on~$R$. The first is bijective on projections, so its kernel contains no nonzero projection. By normality the kernel is zero. Its range contains every projection of~$M$ and is norm closed, so it is all of~$M$. Hence~$r_1$ is a normal $*$-isomorphism, and~$r_2r_1^{-1}$ is the desired extension with graph~$R$. Uniqueness follows from the norm density of the span of the projections.
\end{proof}

The crucial hypothesis is equality in~\eqref{eqgraph}. Containment alone would allow the entire product, whose first projection can have a large kernel.

\subsection{The two central summands}

A \emph{signed map} is a normal unital complex-linear map preserving the involution and either preserving multiplication (sign~$+1$) or reversing it (sign~$-1$). A bijective signed map is a \emph{signed isomorphism}. A signed map has both signs exactly when its image is commutative.

An ortholattice isomorphism between the projection lattices of two infinite type~I factors extends uniquely to a signed isomorphism. Indeed, write the factors as full operator algebras by Lemma~\ref{typeI}. The isomorphism preserves maximal orthogonal families of rays, so the Hilbert dimensions agree. Identify the two spaces unitarily. The ray bijection preserves orthogonality in both directions, so Uhlhorn's theorem~\cite{Uhlhorn} applies in the form of~\cite[Lemma 3.8]{Geher}. For a unitary or antiunitary implementer~$W$, respectively, the extensions are
\begin{equation*}
 x\longmapsto WxW^{-1}\qquad\text{or}\qquad x\longmapsto Wx^*W^{-1}\,.
\end{equation*}
The adjoint in the second formula ensures complex linearity. The extensions agree with the given lattice map on all projections because each projection is a join of rays. Spectral approximation gives uniqueness.

\begin{lemma}\label{blocks}
Let~$B,D$ be ambient and let~$j:B\times D\smon E$ be a monomorphism into an ambient object. There is a central decomposition~$M_j=A_1\oplus A_2$ into infinite type~I factors and there are signed isomorphisms
\begin{equation*}
 \lambda:F_B\longrightarrow A_1,\qquad \mu:F_D\longrightarrow A_2
\end{equation*}
such that~$\theta_j(x,y)=(\lambda(\theta_B x),\mu(\theta_D y))$ for~$x\in UB$ and~$y\in UD$.
\end{lemma}

\begin{proof}
By Corollary~\ref{iso}, $\theta_j$ identifies the product ortholattice~$UB\times UD$ with~$\Prj(M_j)$. The images of~$(1,0)$ and~$(0,1)$ are complementary central projections~$z_1,z_2$. Put~$A_i=z_i M_j$. The intervals below the two projections, with relative orthocomplements, are the projection lattices of these summands. Each is irreducible with atoms and an infinite orthogonal family of nonzero elements. Lemma~\ref{typeI} makes both summands infinite type~I factors. Extending the interval isomorphisms as above gives~$\lambda,\mu$. The formula follows by writing~$(x,y)=(x,0)\vee(0,y)$.
\end{proof}

The factors~$A_1,A_2$ may act with arbitrary multiplicities on their respective subspaces of~$H_E$. The two isomorphisms compare abstract factors, so no choice of a direct sum decomposition of~$H_E$ into copies of~$H_B$ and~$H_D$ is required.

\subsection{Recovering the arrows}

For a fixed~$j$ as in Lemma~\ref{blocks} put
\begin{equation*}
 \epsilon_j=\operatorname{sgn}(\lambda)\operatorname{sgn}(\mu)\,.
\end{equation*}
Both signs are unambiguous because the factors are noncommutative. We keep the coordinates~$\theta_B,\theta_D,\theta_E$ fixed for now.

\begin{proposition}[Graph criterion]\label{graph}
Let~$m:X\smon B$ and~$n:Y\smon D$ be monomorphisms. The functions
\begin{equation*}
 \theta_n\circ Uf\circ\theta_m^{-1}:\Prj(M_m)\longrightarrow\Prj(M_n),
 \qquad f:X\to Y\,,
\end{equation*}
are precisely the restrictions of maps~$M_m\to M_n$ of sign~$\epsilon_j$. Each function determines both the arrow and the extending map uniquely.
\end{proposition}

\begin{proof}
Let~$u=\theta_n\circ Uf\circ\theta_m^{-1}$. The graph map~$k=j\langle m,nf\rangle$ is monic. By Lemmas~\ref{sub} and~\ref{blocks} its associated algebra~$M_k$ has projection set
\begin{equation}\label{pairgraph}
 \Prj(M_k)=\{(\lambda(p),\mu(u(p))):p\in\Prj(M_m)\}\,.
\end{equation}
By spectral approximation, $M_k\subseteq\lambda(M_m)\oplus\mu(M_n)$. The two summands have units~$z_1,z_2$, so their direct sum has the same unit as~$M_k$. Lemma~\ref{algraph} gives a normal unital $*$-homomorphism~$\Psi:\lambda(M_m)\to\mu(M_n)$ with graph~$M_k$. Thus~$\Phi=\mu^{-1}\Psi\lambda$ on~$M_m$ has sign~$\epsilon_j$ and extends~$u$.

Conversely, let~$\Phi:M_m\to M_n$ have sign~$\epsilon_j$ and put~$u=\Phi|_{\Prj(M_m)}$. Then~$\mu\Phi\lambda^{-1}$ is multiplicative on~$\lambda(M_m)$ because the three signs multiply to~$+1$. Its graph is a unital von Neumann subalgebra~$R\subseteq M_j$ with projection set equal to the right side of~\eqref{pairgraph}.

By Lemma~\ref{sub} there is a mono~$k:Z\smon E$ with~$M_k=R$. Inclusion in~$M_j$ gives a factorization~$k=j\langle h_1,h_2\rangle$. The two coordinates in~\eqref{pairgraph} show that the images of~$Uh_1$ and~$Uh_2$ lie in those of~$Um$ and~$Un$, respectively. Applying Lemma~\ref{sub} in~$B$ and~$D$ gives~$h_1=ms$ and~$h_2=nt$ for arrows~$s:Z\to X$ and~$t:Z\to Y$. On~$\Prj(R)$ the first coordinate~$\operatorname{pr}_1$ is bijective onto~$\Prj(\lambda(M_m))$. The graph identities give
\begin{equation*}
 \theta_m\circ Us=\lambda^{-1}\circ\operatorname{pr}_1\circ\theta_k,\qquad
 \theta_n\circ Ut=u\circ\theta_m\circ Us\,.
\end{equation*}
The first identity makes~$Us$ bijective, so Corollary~\ref{iso} makes~$s$ invertible. The second shows that~$ts^{-1}$ induces~$u$.

Faithfulness of~$U$ determines the arrow. Spectral approximation determines the extension, even when its image is commutative.
\end{proof}

\section{Multiplication and representation dimension}\label{completion}

Proposition~\ref{graph} leaves a relative sign for each representation of a product. To fix all signs at once, we use the same object with matrix algebra~$\Mat$ inside every ambient object. Its identity arrow will compare any two choices of coordinates.

\subsection{A common matrix algebra}

\begin{lemma}\label{orient}
The coordinates~$\theta_B$ can be chosen so that~$\epsilon_j=+1$ for every pair of ambient objects and every~$j$ in Lemma~\ref{blocks}.
\end{lemma}

\begin{proof}
Fix an ambient~$B_0$. Every infinite-dimensional Hilbert space~$H$ admits a unitary identification~$H\iso\cpx^2\otimes H$. Hence each~$F_B$ contains a unital copy of~$\Mat$, acting on the first tensor factor. By Lemma~\ref{sub} choose~$c:C\smon B_0$ representing such a copy, and identify~$M_c$ with~$\Mat$. We keep~$\theta_{B_0}$ fixed.

Still in the original coordinates, for each~$B\ne B_0$ choose an embedding~$j_B:B_0\times B\smon E$ into an ambient object. A unital embedding of~$M_c$ into~$F_B$ and its composite with matrix transposition on~$M_c$ supply both possible signs. Choose the one of sign~$\epsilon_{j_B}$. Proposition~\ref{graph} applied to~$c$ and~$\id_B$ gives an arrow~$i_B:C\to B$ inducing this map on projections. It is monic because~$Ui_B$ is injective and~$U$ is faithful.

If the chosen map reverses multiplication, postcompose~$\theta_B$ with transposition on~$F_B$ in an orthonormal basis. This is an ortholattice automorphism on projections and reverses multiplication on operators. With~$i_{B_0}=c$, we now have normal unital $*$-isomorphisms
\begin{equation*}
 \rho_B:M_c\longrightarrow M_{i_B},\qquad
 \rho_B|_{\Prj(M_c)}=\theta_{i_B}\theta_c^{-1}\,.
\end{equation*}
Here~$M_{i_B}$ is taken in the new coordinates. Its projections are exactly the images of the projections of~$M_c$, which proves surjectivity by spectral approximation.

Now take \emph{any}~$j:B\times D\smon E$ and compute its sign in the new coordinates. Apply Proposition~\ref{graph} to~$\id_C$ using~$i_B$ and~$i_D$ as the two representations of~$C$. The unique extension of its point map is
\begin{equation*}
 \rho_D\rho_B^{-1}:M_{i_B}\longrightarrow M_{i_D}\,.
\end{equation*}
This is a multiplicative isomorphism with noncommutative image, so its only sign is~$+1$. Hence~$\epsilon_j=+1$, independently of all the initial choices of product embeddings.
\end{proof}

The use of~$\Mat$ here depends on its noncommutativity and the existence of its unital representations in every infinite dimension. No extension theorem for its own projection lattice is needed.

\subsection{The equivalence and the powers of the initial object}

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{classification}]
Use the coordinates of Lemma~\ref{orient}. For each nonterminal~$X$ choose~$m_X:X\smon B_X$ with~$B_X$ ambient, taking the identity for ambient~$X$. Put
\begin{equation*}
 F(X)=M_{m_X},\qquad
 F(f)|_{\Prj(F(X))}=\theta_{m_Y}\circ Uf\circ\theta_{m_X}^{-1}
 \quad(f:X\to Y)\,.
\end{equation*}
Proposition~\ref{graph} supplies a unique normal unital $*$-homomorphism~$F(f)$ with this restriction. Uniqueness gives the identity and composition laws. The converse in the proposition gives fullness, and faithfulness follows from that of~$U$. Applying the proposition to~$\id_X$ in two representations, in both directions, gives mutually inverse normal $*$-isomorphisms between the resulting algebras.

Send terminal objects to zero. There is exactly one arrow into a terminal object and there are no arrows from a terminal to a nonterminal object. This agrees with the unital convention, so~$F$ extends to a fully faithful functor on~$\CC$.

Let~$\segm$ consist of the infinite small cardinals~$\kappa$ with~$\kappa\le\dim H_B$ for some ambient~$B$. This is a nonempty initial segment. Every~$F(X)$ belongs to~$\W_{\segm}$. Conversely, let~$N$ be a nonzero object of~$\W_{\segm}$. Choose a faithful normal unital representation on~$K$ with~$\dim K\le\kappa$ for some~$\kappa\in\segm$. Then choose an ambient~$B$ with~$\kappa\le\dim H_B$. Since~$K\ne0$ and~$H_B$ is infinite-dimensional, we have~$K\otimes H_B\iso H_B$. Amplification therefore realizes~$N$ as a unital von Neumann subalgebra of~$F_B$. Lemma~\ref{sub} realizes this subalgebra by a monomorphism into~$B$. Independence of the representation gives essential surjectivity onto~$\W_{\segm}$.

To see uniqueness, take \emph{any} nonempty initial segment~$\segm$ and compute the powers of~$\cpx$ in~$\W_{\segm}$. If~$S$ is infinite with~$|S|\in\segm$, the algebra~$\ell^\infty(S)$ acts diagonally on~$\ell^2(S)$ and is the power of~$\cpx$ indexed by~$S$. Indeed, a family of normal unital characters defines the required map into~$\ell^\infty(S)$, since characters are contractive and bounded increasing suprema are computed coordinatewise.

Conversely, suppose that~$A$ is such a power in~$\W_{\segm}$ for an infinite small~$S$. Representability gives~$UA\iso (U\cpx)^S$. The order witnesses in~\eqref{order} assemble coordinatewise by the same universal property, and complementation is coordinatewise as well. Thus~$\Prj(A)\iso\{0,1\}^S$ as ortholattices. The singleton subsets give~$|S|$ pairwise orthogonal nonzero projections. A faithful representation on a space of dimension at most~$\kappa\in\segm$ therefore forces~$|S|\le\kappa$, so~$|S|\in\segm$.

Equivalences preserve and reflect powers of the initial object. This proves~\eqref{sizes} and hence uniqueness. Proposition~\ref{concrete} gives the axioms for every~$\W_{\segm}$. When every small power exists, all infinite small cardinals occur. Every nonzero von Neumann algebra has a faithful normal representation on a small Hilbert space, for instance the direct sum of the GNS representations of its normal states~\cite{Tak}. Conversely, in~$\W$ the powers are the bounded products~$\ell^\infty(S)$, with the empty product equal to zero.
\end{proof}

\paragraph{The nonzero convention.}
To recognize the category of nonzero algebras, omit the terminal object requirement in~\ref{ax1}, require the embedding in~\ref{ax2} for every object, and ask for all nonempty small powers of~$I$. The proof applies without the step adjoining zero. In fact a terminal object could then have no embedding in an ambient object, since its two distinguished points coincide.

\section{Autoequivalences}\label{symmetries}

Reversing multiplication everywhere preserves the category. Write~$\Op$ for the covariant functor sending~$M$ to~$M^{\op}$ and leaving the underlying linear maps unchanged. It preserves every~$\W_{\segm}$, since transposition on~$\BH(H)$ turns a faithful normal representation of~$M$ into one of~$M^{\op}$ on the same space.

\begin{theorem}\label{rigid}
For every nonempty initial segment~$\segm$, the category of autoequivalences of~$\W_{\segm}$ and all natural transformations between them is equivalent to the discrete category on~$\Id$ and~$\Op$. In particular, the group of natural isomorphism classes under composition is cyclic of order two.
\end{theorem}

\begin{proof}
Let~$G$ be an autoequivalence. Initiality gives a canonical identification of~$G(I)$ with~$I$, and the ordered product projections then identify~$G(P)$ with~$P$ and~$G(Q)$ with~$Q$. Write~$\delta:P\to G(P)$ for the resulting comparison. Sending a point~$p:P\to M$ to~$G(p)\delta$ gives bijections
\begin{equation*}
 \eta_M:\Prj(M)\longrightarrow\Prj(GM),\qquad
 \eta_N(f(p))=G(f)(\eta_M(p))\quad(f:M\to N)\,.
\end{equation*}
The identifications respect~$a,b,\tau$, so full faithfulness and~\eqref{order} make these bijections ortholattice isomorphisms. They intertwine the automorphisms of~$M$ with those of~$G(M)$, so~$G$ preserves ambient objects. By Proposition~\ref{concrete} and the ray argument in Section~\ref{graphs}, each~$\eta_B$ for ambient~$B$ extends to a unique signed isomorphism~$\alpha_B:B\to G(B)$.

For a nonzero~$M$ choose a normal unital embedding~$m:M\smon B$ into an ambient object. The equivalence preserves monomorphisms, so~$G(m)$ is injective. Naturality on projections gives
\begin{equation*}
 \alpha_B\big(m(M)\big)=G(m)\big(G(M)\big)\,,
\end{equation*}
since the two von Neumann subalgebras have the same projections. Thus~$\alpha_M=G(m)^{-1}\alpha_B m$, with the inverse taken on the image, is a signed isomorphism extending~$\eta_M$. Spectral approximation makes it independent of~$m$.

Take~$M=\Mat$. This algebra embeds unitally into every ambient~$B$, so~$\alpha_{\Mat}$ has the sign of each~$\alpha_B$. Its noncommutative image forces these signs to agree. The restriction formula gives that common sign on every object, allowing both signs on commutative algebras. The component at zero is unique. Equality on projections now gives~$\alpha_N f=G(f)\alpha_M$ on all elements for every arrow~$f$. With positive sign this is a natural isomorphism~$\Id\to G$. With negative sign the same maps, viewed as homomorphisms~$M^{\op}\to G(M)$, give a natural isomorphism~$\Op\to G$.

Finally let~$\beta$ be any natural transformation between two of the functors~$\Id,\Op$. Its component at~$\cpx$ is forced, and naturality for the two projections~$\cpx^2\to\cpx$ forces~$\beta_{\cpx^2}=\id$. Naturality for every~$\cpx^2\to M$ then fixes every projection of~$M$. By linearity and continuity each component is the identity on the underlying vector space. Between distinct functors this would make the identity on~$\Mat$ reverse multiplication, which is impossible. Each functor therefore has only its identity endomorphism, and there is no transformation between them in either direction. Conjugating by the natural isomorphisms constructed above reduces every transformation between autoequivalences to one of these cases. Since~$\Op^2=\Id$, the assertion about composition follows.
\end{proof}

\end{document}